\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,array,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\inp}[1]{\textsf{#1}}
\newcommand{\Rfour}{R(3,3,3,3)}
\title{An upper bound of 59 for the Ramsey number $\Rfour$,\\ with a complete proof in Lean}
\author{Tomoaki Kobayakawa\\ \small MEEQ Inc., Tokyo, Japan\\ \small ORCID: 0009-0004-6716-8016}
\date{3 January 2027 (version 2; version 1: 1 January 2027)}
\begin{document}
\maketitle

\begin{abstract}
We show that every four-colouring of the edges of $K_{59}$ contains a monochromatic triangle, so that
$\Rfour\le 59$. The previous bounds were $62$ (Fettes, Kramer and Radziszowski, 2004) and $60$
(Tatarevic, preprint, 2026). The theorem is reduced to ten finite statements, which are settled by computer. Five of them restrict the edges
whose colour occurs at least $15$ times at one end and at most $14$ times at the other. The others, apart from one simple case, concern a single vertex of
degrees $16,14,14,14$ and the edges between two of its neighbourhoods. The whole proof, including all computations, is
checked by the kernel of the proof assistant Lean~4. It uses only the three standard axioms of Lean.
To bring the computations within reach of the kernel, cases that differ only in the colours of a few edges are settled together by leaving these edges out, and many cases are treated at once as binary digits of large natural numbers.
The bounds $R(3^5)\le292$, $R(3^6)\le1\,747$ and $R(3^7)\le12\,224$ and the bound $S(7)\le12\,222$ for the Schur number follow, also in Lean.
\end{abstract}

\section{Introduction}
A colouring of the edges of a complete graph is \emph{good} if it has no monochromatic triangle. The Ramsey number
$\Rfour$ is the least $n$ such that $K_n$ has no good colouring with four colours. Greenwood and Gleason~\cite{GG}
proved $R(3,3,3)=17$, which gives $\Rfour\le 66$. The best lower bound, $51\le\Rfour$, is due to Chung~\cite{Chu}.
Upper bounds of $65$ (Whitehead; Folkman), $64$ (S\'anchez-Flores) and $62$ (Kramer, 1995, without a computer) are recorded in~\cite{Slides}.
Fettes, Kramer and Radziszowski~\cite{FKR} proved $\Rfour\le 62$ with the help of a computer; this is the bound listed in the current edition of
Radziszowski's survey~\cite{Rad}. A recent preprint of Tatarevic~\cite{Tat} gives $\Rfour\le 60$.

\begin{theorem}\label{thm:main}
Every four-colouring of the edges of $K_{59}$ contains a monochromatic triangle. Hence $\Rfour\le 59$.
\end{theorem}

This is a theorem of Lean~4 without hypotheses. In Lean it reads
\begin{center}\small\ttfamily
\begin{tabular}{@{}l@{}}
theorem Ramsey.ramsey59 (c : Fin 59 $\to$ Fin 59 $\to$ Fin 4) :\\
\quad$\exists$ i j k, i < j $\wedge$ j < k $\wedge$ c i j = c i k $\wedge$ c i j = c j k
\end{tabular}\end{center}
Here \texttt{Fin n} is the set $\{0,\dots,n-1\}$, and \texttt{c i j} is the colour of the edge $ij$. Only pairs with $i<j$ occur in the conclusion, so nothing has to be assumed about \texttt{c j i}. The statement uses nothing but Lean's own library and can be read without looking at any of our definitions.

All finite checks used in the proof are carried out by the Lean kernel, the small part of Lean that checks every step of a proof. Lean also reports the axioms on which a theorem depends. A gap in a proof (\texttt{sorry}) would appear among them, and so would a result that is taken over from a compiled program without a check by the kernel (\texttt{native\_decide}). For our theorems Lean reports only its three standard axioms: propositional extensionality (\texttt{propext}), the axiom of choice (\texttt{Classical.choice}) and the soundness of quotients (\texttt{Quot.sound}).

Let $S(k)$ be the largest $N$ such that $\{1,\dots,N\}$ can be partitioned into $k$ classes, none containing $x,y,z$ with $x+y=z$
($x=y$ allowed).

\begin{corollary}\label{cor:schur}
$R(3^5)\le292$, $R(3^6)\le1\,747$ and $R(3^7)\le12\,224$, where $3^k$ stands for $k$ entries equal to $3$; and $S(7)\le 12\,222$.
\end{corollary}

\paragraph{How the computations fit into the kernel.} The kernel is much slower than a compiled program, and the ten statements consist of a large number of cases. Two devices bring them within its reach.
\begin{enumerate}
\item \emph{Edges left out.} Many cases differ only in the colours of a few edges. We leave these edges out: nothing is assumed about their colours, and no triangle containing them is used. One computation then settles all cases that agree on the other edges. For one of the ten statements this turns $115\,905$ cases into $12\,962$ merged ones and $704$ exceptions; for others, $306$ tables into $22$ (Sections~\ref{sec:three} and~\ref{sec:rect}). That every case is covered is proved in the kernel as well.
\item \emph{Many cases in one number.} The kernel has fast arithmetic for large natural numbers. So we let the $t$-th binary digit of a number stand for the $t$-th step of a case distinction, or for the $t$-th of the possible colourings of the edges from one vertex to a given set. One bitwise operation then acts on up to $65\,536$ steps, or on all of these colourings, at once (Section~\ref{sec:comp}).
\end{enumerate}
Neither device is tied to this problem. The first has been used before. For $R(4,5)=25$, McKay and Radziszowski~\cite{MR} grouped similar graphs by deleting vertices, and Gauthier and Brown~\cite{GB}, who proved this theorem in the proof assistant HOL4, by leaving single edges without a colour. There the remaining problems are given to a SAT solver, and its proofs are checked by the kernel of HOL4. Here the kernel of Lean checks lists of steps that are designed for the second device.

\paragraph{Relation to version 1.} In version~1 of this paper (1 January 2027) the theorem was reduced in Lean to ten finite statements. These were established outside Lean, partly with the SAT solver CaDiCaL~\cite{Cad} and partly by exhaustive search. Only the weaker bound $\Rfour\le60$ was proved completely in Lean there. In the present version five of the ten statements are replaced by five others, which are easier to check and lead to a much shorter reduction (Section~\ref{sec:red}), and all ten are proved inside the Lean kernel (Section~\ref{sec:comp}). The proof does not rely on a SAT solver. The computations of version~1 are not needed here; they are an independent confirmation of the result.

\paragraph{Relation to other work.} Like~\cite{Tat}, our proof uses the classification of small three-coloured neighbourhoods and a reduction in Lean.
We had read~\cite{Tat} before finding this proof, and some ideas are common to both. The first is the distinction between colours that occur at least $15$ times at a vertex (called critical there) and the others. The second is the role of edges whose colour is critical at one end only; for two of the degree profiles (the possible quadruples of degrees at a vertex) these are the entrances of~\cite{Tat}. The third is the use of the known three-colourings to restrict the edges between two neighbourhoods. No formula, program, table or certificate of~\cite{Tat} is used here.

The reduction is different. The main step in~\cite{Tat} bounds, for each degree profile, the number of vertices in whose large neighbourhoods a given vertex lies, and compares these bounds by a count over all vertices. We do not use this count. We take the edges that cross the threshold between $14$ and $15$ as the starting point, whatever the degrees at their ends, and restrict them one at a time. A short argument (Lemma~\ref{lem:uniform}) shows that a colour without such edges occurs at least $15$ times at every vertex or at most $14$ times at every vertex, and Proposition~\ref{prop:cases} then leaves only two forms for the whole colouring. After completing the proof we learned of the working draft~\cite{K58}, which aims at $\Rfour\le58$. It does not prove a new bound, but contains an argument of the same kind as Lemma~\ref{lem:uniform}.

Several small Ramsey numbers, among them $R(3,3,3)=17$, were proved in Lean by Kejriwal~\cite{Kej}. Complete Lean proofs of upper bounds for $\Rfour$ were given by McKenna~\cite{McK} for $62$ and in version~1 of this paper for $60$. In the formalisation of~\cite{Tat} the finite cases are propositional formulas for a SAT solver, and the unsatisfiability of these formulas is a hypothesis of the final theorem.

Section~\ref{sec:thr} introduces the threshold, Section~\ref{sec:red} gives the reduction as an ordinary mathematical proof, Section~\ref{sec:comp} describes the finite statements and how the kernel checks them, Section~\ref{sec:check} states what has been checked and what has to be trusted, and Section~\ref{sec:cons} derives Corollary~\ref{cor:schur}.

\section{Degrees and the threshold}\label{sec:thr}
In this section and the next we consider a good four-colouring of $K_{59}$ and look for a contradiction.
For a vertex $v$ and a colour $i$ let $N_i(v)$ be the set of vertices joined to $v$ in colour $i$, and $d_i(v)=|N_i(v)|$. We also say that colour $i$ has degree $d_i(v)$ at $v$.
The following bounds are well known; they rest on $R(3,3,3)=17$~\cite{GG}. No edge inside $N_i(v)$ has colour $i$. So $N_i(v)$ carries a good three-colouring, which has at most $16$ vertices, and
\begin{equation}\label{eq:deg}
d_i(v)\le 16,\qquad \sum_i d_i(v)=58,\qquad d_i(v)\ge 58-3\cdot16=10 .
\end{equation}

\begin{definition}
Colour $i$ is \emph{high} at $v$ if $d_i(v)\ge 15$, and \emph{low} otherwise. We also say that $v$ is high or low in $i$. A colour is high on a set of vertices if it is high at each of them.
A vertex is \emph{solo} in $i$ if $i$ is its only high colour, and \emph{solo} if it is solo in some colour. An edge $sr$ of colour $i$ is a \emph{crossing} from $s$ to $r$ if $i$ is high at $s$ and low at $r$.
\end{definition}

Since $4\cdot14<58$, each vertex has a high colour. If $v$ is solo in $i$, then $d_i(v)\ge 58-3\cdot14=16$, so its degree is
$16$ in colour $i$ and $14$ in each other colour.

\begin{lemma}\label{lem:uniform}
If colour $i$ has no crossing, then $i$ is high at every vertex or low at every vertex.
\end{lemma}
\begin{proof}
Suppose $i$ is high at $v$ and low at $w$. As there is no crossing, $i$ is high on all of $X=N_i(v)$ and low on all of
$Y=N_i(w)$. So $X$ and $Y$ are disjoint, and no edge between them has colour $i$. No edge inside $X$ or inside $Y$ has colour $i$
either. Hence $X\cup Y$ carries a good three-colouring on at least $15+10=25$ vertices, contradicting $R(3,3,3)=17$.
\end{proof}

The lemma is the starting point of the proof: a good colouring either has a crossing, whose two ends are both strongly
restricted, or has the same high colours everywhere.
\section{The reduction}\label{sec:red}
\subsection{Tables}
Up to renaming the vertices and the colours there are exactly two good three-colourings of $K_{16}$ \cite{KS}, two of $K_{15}$ \cite{Hei},
each obtained by deleting a vertex from one of the former, and $115$ of $K_{14}$ \cite{PR}. If only the vertices may be renamed, the first two numbers remain $2$ and the last one
becomes $651$. We call these colourings \emph{tables}. That the three lists are complete is also proved in Lean, by case distinctions that the kernel checks in a few minutes.

A table on $14$, $15$ or $16$ vertices describes the colours inside a neighbourhood $N_i(v)$ of that size. In it every vertex has at most five neighbours in each of the three colours, since $R(3,3)=6$.

\begin{lemma}\label{lem:tables}
Take a good three-colouring on $16$ vertices, and let $k$ be one of its colours.
\begin{enumerate}
\item[(1)] Every vertex has degree $5$ in colour $k$, and two vertices have at most two common neighbours in colour $k$.
\item[(2)] If four vertices form a cycle in colour $k$, every other vertex has an edge of colour $k$ to the cycle.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) In both tables the graph of each colour is the Clebsch graph: it has degree $5$ and no triangle, and two vertices that are not joined have exactly two common neighbours. Two vertices that are joined have none. (2) The cycle has no chord of colour $k$, so each of its vertices has three more neighbours in colour $k$. These twelve edges go to the twelve other vertices. None of these is joined in colour $k$ to two neighbouring vertices of the cycle, nor, by (1), to two opposite ones, since these already have two common neighbours on the cycle. So each of the twelve vertices receives exactly one edge.
\end{proof}

\subsection{Five statements on crossings}
The first five finite statements concern a single edge. Each says that a configuration does not occur in a good four-colouring on $59$ vertices. Colours denoted by different letters are distinct.
\begin{description}
\item[\inp{nm}] An edge $sr$ of colour $i$ with $d_i(s)=16$ such that at least two colours other than $i$ are high at $r$; here $i$ may be high or low at $r$.
\item[\inp{p}] A crossing from $s$ to $r$ in colour $i$ with $d_i(s)=16$ and $r$ solo.
\item[\inp{x}] A crossing from $s$ to $r$ in colour $i$ with $d_i(s)=15$, where $r$ has a colour of degree $16$ and a second high colour.
\item[\inp{five}] A crossing from $s$ to $r$ in colour $c$ with $d_c(s)=15$, where $d_i(r)=d_j(r)=15$ and $r$ has $5$, $5$, $4$ neighbours of
colours $i,j,k$ in $N_c(s)$.
\item[\inp{four}] A crossing from $s$ to $r$ in colour $c$ with $d_c(s)=15$, where $d_i(r)=d_j(r)=15$ and $d_c(r)=d_k(r)=14$, and $r$ has $4$, $5$, $5$ neighbours of
colours $i,j,k$ in $N_c(s)$.
\end{description}

\subsection{Restricting crossings}
\begin{proposition}\label{prop:cross}
Assume \inp{nm}, \inp{p}, \inp{x}, \inp{five} and \inp{four} do not occur. Let $sr$ be an edge of colour $i$ with $i$ high at $s$.
\begin{enumerate}
\item[(i)] If $d_i(s)=16$, then $i$ is high at $r$.
\item[(ii)] If $r$ is not solo, then $i$ is high at $r$.
\end{enumerate}
\end{proposition}
\begin{proof}
Suppose that $i$ is low at $r$. If $r$ is not solo, it has at least two high colours, all different from $i$, and $d_i(s)=16$ is excluded by \inp{nm}. If $r$ is solo, $d_i(s)=16$ is excluded by \inp{p}.
This proves (i). For (ii) let $r$ be not solo, still with $i$ low at $r$. By (i), $d_i(s)=15$. If some colour has degree $16$ at $r$, use \inp{x}. Otherwise all degrees at $r$ are at most $15$.
The other $14$ vertices of $N_i(s)$ are joined to $r$ in three colours, at most five times in each, so the numbers are $5,5,4$. If both colours with five neighbours
have degree $15$ at $r$, we are in \inp{five}. If not, one of these two colours is low at $r$, and so is $i$. Since $r$ has at least two high colours, the other colour with five neighbours and the colour with four neighbours both have degree $15$. The two low colours have degree at most $14$ and together $58-30=28$, so each has degree $14$. This is \inp{four}.
\end{proof}

\subsection{Two global cases}
\begin{proposition}\label{prop:cases}
Assume in addition to the conclusions of Proposition~\ref{prop:cross} that \inp{nm} does not occur. Then one of the following holds.
\begin{enumerate}
\item[(a)] Some colour $c$ is high at every vertex.
\item[(b)] There are colours $c\ne i$ such that every vertex is solo in $c$, solo in $i$, or high in both, and there are solo vertices of both kinds.
\end{enumerate}
\end{proposition}
\begin{proof}
If no colour has degree $16$ anywhere, there is no solo vertex, so by (ii) there is no crossing. By Lemma~\ref{lem:uniform} the set of high colours is the same at every vertex, and (a) holds. So assume that some colour has degree $16$ somewhere.

Let $d_c(s)=16$ and $X=N_c(s)$. By (i), $c$ is high on $X$. Every vertex $v\notin X$ has an edge of colour $c$ to $X$, since otherwise $X\cup\{v\}$ would carry a good three-colouring on $17$ vertices.
By (ii), $c$ is then high at $v$ unless $v$ is solo in another colour. So for each colour $c$ of degree $16$ somewhere,
\begin{equation}\label{eq:either}
\text{every vertex is high in $c$ or solo in a colour other than $c$.}
\end{equation}
Suppose (a) fails. Then there is a vertex $v$ solo in some $i\ne c$. Its degree in $i$ is $16$, so \eqref{eq:either} holds for $i$ too, and since $i$ is not high everywhere there is also a vertex solo in a colour other than $i$.
It remains to show that no third colour $k$ has degree $16$ anywhere. If one had, every vertex that is not solo would be high in $c$, $i$ and $k$ by \eqref{eq:either}. By \inp{nm} such a vertex is not in $X$. So all vertices of $X$ are solo, and, being high in $c$, solo in $c$, with degree $16$ in $c$.
Since $v$ is solo in $i$, colour $c$ is low at $v$, so $v\notin X$. Hence $v$ is joined to some $x\in X$ in colour $c$, and (i) makes $c$ high at $v$, a contradiction. Hence solo vertices are solo in $c$ or in $i$, both kinds exist, and all other vertices are high in both.
\end{proof}
\subsection{Five statements on a single vertex}\label{sec:five}
\begin{definition}
Let $r$ be solo in $c$, and let $i\ne c$. The $16$ vertices of $N_c(r)$ are the \emph{rows} and the $14$ vertices of $N_i(r)$ the \emph{columns} at $r$ in direction $i$. The \emph{width} $w_i(x)$ of a row $x$ is the number of columns joined to $x$ in colour $c$. We speak of a \emph{board} if $c$ is high at all rows and all columns.
\end{definition}

Let $x$ be a row of a board, and let $j$ and $k$ be the two other colours. No edge inside $N_c(r)$ has colour $c$. So the $d_c(x)-1$ neighbours of $x$ in colour $c$ other than $r$ lie in $N_i(r)$, $N_j(r)$ and $N_k(r)$. Each of these three sets contains at most five of them, because $R(3,3)=6$ and only two colours can occur between two such neighbours in the same set. Since $d_c(x)\ge15$, we have
\begin{equation}\label{eq:width}
w_i(x)+w_j(x)+w_k(x)=d_c(x)-1,\qquad w_i(x)\in\{4,5\},\qquad w_i(x)=5\ \text{ if $x$ is solo in $c$.}
\end{equation}

The remaining finite statements say that the following configurations do not occur in a good four-colouring on $59$ vertices. Here $\{c,i,j,k\}$ is the set of colours, a board is always the board in direction $i$ at a vertex $r$ that is solo in $c$, and the width is $w_i$.
\begin{description}
\item[\inp{pair}] Two colours that are both high at every vertex.
\item[\inp{short}] A board in which some row has width $4$, every row of width $4$ is high in $i$, and all rows but at most one are solo in $c$ or high in $i$.
\item[\inp{full}] A board in which all rows have width $5$, and every row is solo in $c$ or high in $i$.
\item[\inp{wide}] A board in which at most one row has width $4$, at most seven rows are not solo in $c$, and one of the following holds. (1)~Every row of width $4$ is high in $i$. (2)~There is a row $b$ of width $5$ that is high in $i$, and every other row either has width $5$ and is solo in $c$ or high in $i$, or is high in one of the colours $j,k$ and joined to $b$ in the other one.
\item[\inp{lead}] A board with a row $b$ of width $5$ that is high in $i$, such that each other row either has width $5$ and is solo in $c$, or is high in $j$ and joined to $b$ in colour $k$.
\end{description}

\begin{theorem}\label{thm:red}
Every good four-colouring of $K_{59}$ contains at least one of the ten configurations.
\end{theorem}
The ten finite statements say that none of the configurations occurs. Together with them, Theorem~\ref{thm:red} proves Theorem~\ref{thm:main}.

By Proposition~\ref{prop:cases} it suffices to prove the following.

\begin{proposition}\label{prop:last}
Assume the conclusions of Proposition~\ref{prop:cross}, that \inp{nm} does not occur, and (a) or (b) of Proposition~\ref{prop:cases}. Then one of \inp{pair}, \inp{short}, \inp{full}, \inp{wide}, \inp{lead} occurs.
\end{proposition}
\begin{proof}
\emph{No solo vertex.} If there is no solo vertex, there is no crossing by (ii) of Proposition~\ref{prop:cross}, and by Lemma~\ref{lem:uniform} each colour is high everywhere or low everywhere. Every vertex has at least two high colours, so \inp{pair} occurs.

\emph{Case \textup{(b)}.} Let $r$ be solo in $c$. By (i) of Proposition~\ref{prop:cross}, $c$ is high at all rows. A column $y\in N_i(r)$ is not solo in $i$, since otherwise $d_i(y)=16$ and $i$ would be high at $r$ by (i). So $c$ is high at all columns, and we have a board in direction $i$. Its rows are not solo in $i$, because $c$ is high at them. So each row is solo in $c$ or high in $i$. If some row has width $4$, all rows of width $4$ are high in $i$ by~\eqref{eq:width}, and \inp{short} occurs. Otherwise \inp{full} occurs.

\emph{Case \textup{(a)}, with a solo vertex $r$.} Since $c$ is high everywhere, $r$ is solo in $c$, and there is a board at $r$ in each of the three directions $i,j,k$. As \inp{nm} does not occur, a row that is not solo is high in exactly one colour besides $c$. We say that the row is \emph{of kind} $i$, $j$ or $k$, according to this colour. Let $K_i,K_j,K_k$ be the sets of rows of each kind, and let $g_i$ be the number of rows with $w_i(x)=4$; define $g_j$ and $g_k$ in the same way. Two remarks will be used throughout.

(A) \emph{A row $x$ of kind $i$ and a row $y$ of kind $j$ are joined in colour $k$.} The edge $xy$ does not have colour $c$. If it had colour $i$, then, by (ii) of Proposition~\ref{prop:cross}, $i$ would be high at $y$, which is of kind $j$; and likewise for colour $j$.

(B) \emph{$g_i+g_j+g_k\le|K_i|+|K_j|+|K_k|$.} By~\eqref{eq:width} and $d_c(x)\ge15$, a row has width $4$ in at most one direction, and in none if it is solo.

\emph{At most one kind.} If, say, $K_j$ and $K_k$ are empty, every row is solo in $c$ or high in $i$. As in case (b), \inp{short} or \inp{full} occurs in direction $i$.

\emph{At least two kinds.} We assume that none of \inp{short}, \inp{wide}, \inp{lead} occurs, and derive a contradiction.

(C) \emph{At most six rows are not solo.} Suppose $K_i$ and $K_j$ are not empty. By (A), all vertices of $K_i$ are joined to a vertex of $K_j$ in colour $k$. So neither $c$ nor $k$ occurs inside $K_i$, and $|K_i|\le5$. By symmetry $|K_j|\le5$. By Lemma~\ref{lem:tables}(1) it is impossible that one of the two sets has at least three elements and the other at least two. If $K_k$ is empty, this gives $|K_i|+|K_j|\le6$. If $K_k$ is not empty either, only one colour is left inside each of the three sets, and each has at most two elements.

(D) \emph{$g_l\ge1$ for each direction $l$, and $g_l\ge2$ if $K_l$ is not empty.} Otherwise \inp{wide} occurs in direction $l$. Indeed, by (C) at most six rows are not solo (\inp{wide} allows seven). If there is no row of width $4$, or if the only one is of kind $l$, alternative (1) of \inp{wide} holds. It remains that there is exactly one row $x$ of width $4$, that $x\notin K_l$, and that $K_l$ has an element $b$. Then $b$ has width $5$. Each other row is solo or of kind $l$, and then it has width $5$; or it is of another kind, and then it is joined to $b$ in the remaining colour by (A). So alternative (2) holds.

\emph{Three kinds.} By (B) and (D) at least $2+2+2$ rows are not solo, so by (C) each of $K_i,K_j,K_k$ has exactly two elements. By (A) the rows of kinds $i$ and $j$ form a $4$-cycle in colour $k$, and a row of kind $k$ is joined to it in the colours $i$ and $j$ only. This contradicts Lemma~\ref{lem:tables}(2).

\emph{Two kinds, $i$ and $j$.} By (B) and (D), $|K_i|+|K_j|\ge2+2+1=5$. So by Lemma~\ref{lem:tables}(1), as in (C), one of the two sets has exactly one element, say $K_j=\{q\}$. All other rows are solo in $c$ or of kind $i$, and the latter are joined to $q$ in colour $k$. If $w_j(q)=5$, then \inp{lead} occurs in direction $j$ with $b=q$. If $w_j(q)=4$, then $w_i(q)=5$. By (D) there are rows of width $4$ in direction $i$. They are not solo and differ from $q$, so they are high in $i$. Since $q$ is the only row that is neither solo in $c$ nor high in $i$, \inp{short} occurs in direction $i$.
\end{proof}

Theorem~\ref{thm:red} follows from Propositions~\ref{prop:cross}, \ref{prop:cases} and~\ref{prop:last}. The Lean proof has the same structure. Theorem~\ref{thm:red} is \texttt{Schur.F59.strongCases}, where \inp{wide} is split into its two alternatives. (The parts of the proof are in the namespace \texttt{Schur}, because they were first written for Schur numbers.)

\section{The finite statements}\label{sec:comp}
\subsection{What the kernel computes}
Each of the ten statements is divided into finitely many instances, and each instance into the leaves of a tree of cases. The trees were found by our own search programs. They are stored as certificates, and the Lean kernel evaluates a checking function on them. That the checking function is correct, that the instances cover the whole statement, and that the certificates are accepted, are theorems; the last one is proved by evaluating the checking function inside the kernel (in Lean: \texttt{decide +kernel} or \texttt{rfl}), not by running a compiled program.

The Lean kernel computes slowly in general, but it has fast arithmetic for large natural numbers: sums, differences, products, quotients, remainders, shifts and bitwise operations are done by the GMP library. Both kinds of certificates are designed so that almost all of the work consists of such operations on numbers with up to about a million binary digits. In this way many cases are treated by one arithmetic operation.

\begin{table}[ht]\centering\small
\begin{tabular}{@{}lrrrr@{}}\toprule
Statement & Instances & Steps or leaves & Files & Time (h)\\\midrule
\inp{nm} & $1\,596$ & $97\,367\,462$ & $89$ & $1.5$\\
\inp{x} & $4\,322$ & $328\,019\,403$ & $266$ & $5.2$\\
\inp{five} & $6\,558$ & $917\,834\,663$ & $941$ & $16.6$\\
\inp{four} & $16\,680$ & $2\,419\,211\,315$ & $670$ & $30.6$\\
\inp{p} & $115\,905$ & $1\,023\,335\,361$ & $327$ & $11.8$\\
\inp{pair} & $4$ & $50\,303$ & $56$ & $0.3$\\
\inp{short}, ordinary tables & $306$ & $4\,081\,305$ & $3\,290$ & $2.0$\\
\inp{full}, ordinary tables & $306$ & $455\,268$ & $419$ & $0.2$\\
\inp{lead}, ordinary tables & $306$ & $364\,723$ & $351$ & $0.2$\\
\inp{short}, exceptional tables & $26$ & $3\,980\,308$ & $3\,051$ & $2.3$\\
\inp{full}, exceptional tables & $26$ & $251\,471$ & $233$ & $0.1$\\
\inp{wide}, exceptional tables & $26$ & $2\,728\,102$ & $4\,171$ & $3.2$\\
\inp{lead}, exceptional tables & $26$ & $479\,478$ & $480$ & $0.3$\\
Reduction and lists & & & $1\,073$ & $1.7$\\\midrule
Total & & & $15\,417$ & $76.0$\\\bottomrule
\end{tabular}
\caption{The finite statements. For the first five, a step is one line of a certificate; for the others, a leaf is an end of a case. (A leaf takes much more time than a step, since the steps are treated many at a time.) The last column is the running time of Lean on the files, added up, on the first computer named in Section~\ref{sec:check}; each run uses one thread. Long computations are divided among several files. For \inp{pair}, an instance is a table on the columns and a table on the rows; for the lines below it, a table on the columns, together with both tables on the rows. The $306$ ordinary tables are settled by $22$ computations each for \inp{short} and \inp{full} and $28$ for \inp{lead}, and the leaves are those of these computations; none is needed for \inp{wide} (Section~\ref{sec:rect}). All but $704$ of the instances of \inp{p} are merged into $12\,962$ partial colourings; the $704$ are treated one by one. The steps of \inp{p} count both. The Lean files of the first five statements read $1\,691$ further files with certificates in packed form. The kernel checks the unpacked numbers, so the unpacking need not be trusted.}\label{tab:inputs}
\end{table}

\subsection{Three tables placed together (\inp{nm}, \inp{p}, \inp{x}, \inp{five}, \inp{four})}\label{sec:three}
Let $sr$ be the edge in question, of colour $i$ (called $c$ in \inp{five} and \inp{four}). Put $T=N_i(s)$, and let $X$ and $Y$ be two neighbourhoods of $r$ in colours other than $i$: in \inp{p} the one of size $16$ and one of size $14$, in the other statements two of size $15$ or $16$. The set $T$ contains $r$; the vertices common to $T$ and $X$ are the neighbours of $r$ in $T$ in the colour that belongs to $X$, and likewise for $Y$. An instance consists of tables on $T$, $X$ and $Y$ that agree on the common vertices. Once the three tables are chosen, there are finitely many ways to identify the common vertices. Lean goes through them and checks that each can be carried to one in our list by symmetries of the tables. So the list of $145\,061$ instances is complete up to renaming vertices and colours.

Without $r$, the set $T\cup X\cup Y$ has $34$ to $37$ vertices. The colours inside each of the three sets are known. The colours of the other edges, between $280$ and $351$ in number, are not; we call these edges \emph{open}. In most instances this partial colouring has no good extension. The certificate is a tree of cases. At a node an open edge $e$ and a colour $a$ are chosen; in one branch $e$ has colour $a$, in the other it does not. After each choice two rules are applied as often as necessary: if two edges of a triangle have colour $a$, the third does not; and if three colours are excluded for an edge, it has the fourth. A branch ends when all four colours are excluded for some edge.

The tree is written as a list of steps. A step is given by an edge $e$, a colour $a$ and its \emph{level}, the number of claims that are open before the step. At the beginning the level is $1$: the open claim is that the given partial colouring has no good extension. There are three kinds of steps. They are told apart by the level of the next step.
\begin{enumerate}
\item[(1)] The level stays the same. The step claims that the assumption that $e$ has colour $a$ leads to a contradiction by the two rules alone. From then on, $a$ is excluded for $e$.
\item[(2)] The level goes up by one. It is assumed that $e$ has colour $a$, and the new claim is that this is impossible. When the claim is closed, $a$ is excluded for $e$.
\item[(3)] The level goes down by one. The step claims that what is assumed and excluded at this point leads to a contradiction by the two rules. This closes the claim opened last. (Here $e$ and $a$ have no meaning.)
\end{enumerate}
The exclusions made under an assumption are dropped when its claim is closed. After the last step the level is $0$, so that the first claim is closed, too.

The kernel has to confirm the contradiction at every step of kind (1) or (3). It treats up to $65\,536$ consecutive steps at once. For each open edge and each colour there is one natural number, whose $t$-th binary digit tells whether this colour is excluded for this edge at step $t$. An assumption that $e$ has colour $a$ is expressed by excluding the three other colours for $e$. At the start, these numbers describe the assumptions and exclusions in force at each step, together with the assumption to be refuted if the step is of kind (1). They are obtained from the list by additions: a carry runs exactly through the steps during which an assumption or exclusion stays in force. One round of the two rules, applied to all triangles, is then a fixed sequence of bitwise operations on these numbers. (Triangles with three open edges are used in every third round only.) The number of rounds is fixed for each partial colouring; it is $6$, $9$, $12$ or $15$. To keep it small, exclusions that would otherwise be found only after many rounds are inserted into the list as steps of kind (1), which the kernel checks like all others. After the last round, at every step of kind (1) or (3) there must be an edge for which all four colours are excluded. One number is passed from each part of the list to the next. It describes the claims that are still open, with the assumptions and the exclusions that belong to each of them.

For \inp{p} the instances are merged. The set $Y$ carries one of $651$ tables, and many of the $115\,905$ instances differ only in a few edges inside $Y$. We therefore leave some edges inside $Y$, at most seven, out of the partial colouring: nothing is assumed about their colours, and no triangle containing them is used. All instances that agree on the other edges, up to renaming, are then settled by one tree. In this way $12\,962$ merged instances take care of all instances of \inp{p} but $704$. Without merging, the same search would need about $4.8\times 10^{9}$ steps for \inp{p}, $4.7$ times as many. (This is an estimate. The search was run for $48\,792$ of the instances, and for $450$ of the others, chosen at random.) That every instance is covered is checked in the kernel as well.

In $2\,382$ of the instances ($56$ of \inp{nm}, $223$ of \inp{x}, $528$ of \inp{five}, $871$ of \inp{four} and $704$ of \inp{p}) more vertices are used, because in almost all of them the partial colouring above does have good extensions. We add the vertex $s$ and some of the other vertices joined to $r$ in colour $i$. These vertices are not joined to $s$ in colour $i$. They fall into three groups according to the colour of the edge to $s$. Inside each group two of the four colours are impossible, so it has at most five vertices. Since there are $59$ vertices and no colour has degree more than $16$, the three groups together have at least $m$ vertices, where $m$ is between $9$ and $13$ and depends on the degrees of $r$. The certificate lists some triples $(a_1,a_2,a_3)$ such that every possible triple of group sizes is at least as large as one of them in all three places. For each triple in the list, it refutes the partial colouring enlarged by $s$ and $a_1+a_2+a_3$ further vertices, where this sum is between $2$ and $9$. Only two colours occur inside a group, without a monochromatic triangle, and the vertices of a group can be renumbered. So the colours of some edges inside it may be prescribed: of two edges, one of each colour, in a group of three; of two disjoint edges of each colour in a group of four; and of all ten edges in a group of five, where each colour forms a cycle. These larger partial colourings have $37$ to $45$ vertices and $369$ to $682$ open edges.

\subsection{Rectangles (\inp{short}, \inp{full}, \inp{wide}, \inp{lead})}\label{sec:rect}
Take a board at $r$ in direction $i$. The $16$ rows carry one of the two tables on $16$ vertices, and the $14$ columns one of the $651$ tables on $14$ vertices. If tables that differ only by the exchange of $j$ and $k$ are identified, the latter become $332$; in this section a table on the columns means one of these. The unknowns are the colours of the $16\cdot14$ edges between rows and columns.

\paragraph{Possible rows.} The edges from a row $x$ to the columns form a word of $14$ colours. If a colour is high at a vertex, the corresponding neighbourhood has $15$ or $16$ vertices, and it embeds in a table on $16$ vertices. So the known part of it must do so, too. Since $c$ is high at all rows and columns, this gives conditions on a single word and on the words of two rows.

The word of $x$ must contain $c$ four or five times. Two columns with the same colour $a$ in the word are not joined in colour $a$. The columns having colour $c$ in the word, together with $r$, embed in a table on $16$ vertices. For each column $y$ with colour $c$ in the word, the set consisting of $x$ and the columns joined to $y$ in colour $c$ also embeds in such a table.

For two rows $x$ and $x'$, no column has the colour of the edge $xx'$ in both words. If a column $y$ has colour $c$ in both words, then $x$, $x'$ and the columns joined to $y$ in colour $c$ together embed in a table on $16$ vertices.

 For one table, or for one of the forms described below, there are between $5\,178$ and $111\,923$ possible words. Lean proves that the lists are complete.

\paragraph{The search.} For each of the $16$ rows we keep the set of words that are still possible for it. When the set of one row is reduced, words of the other rows that are not compatible with any of its remaining words are removed. When nothing can be removed in this way, a case distinction is made by the colour of one edge between a row and a column. A case ends when the set of some row is empty. The first distinction is the word of one particular row, the \emph{root}: a row of width $4$ that is high in $i$ for \inp{short}, any row for \inp{full} (for exceptional tables, a row that is high in $i$), and the row $b$ for \inp{lead}. If $i$ is high at the root, its neighbours of colour $i$, five rows and some columns, must embed together in a table on $16$ vertices. This restricts the words of the five rows. Two symmetries are used. Of the words for the root that differ by a symmetry of the table on the columns, only one has to be considered. Between the five rows only the colours $j$ and $k$ occur, so they form a cycle of length five in colour $j$ and another one in colour $k$. A root, together with a starting point and a direction on its cycle in colour $j$, can be chosen in only six ways up to the symmetries of the two tables on the rows: in one way in one table and in five ways in the other.

In the kernel a set of words is one natural number, with one binary digit for each possible word. For many conditions on a word, such as having colour $a$ at a given column, numbers are prepared: one marks the words that satisfy the condition, and for each colour $l\ne c$ another one marks the words that are still possible for a row joined in colour $l$ to a row satisfying it. A reduction tests by one bitwise operation that all remaining words of some row satisfy a condition, and then intersects the set of each other row with one of these prepared sets. The certificate only has to say which conditions are used, in which order.

\paragraph{Ordinary tables.} For $306$ of the $332$ tables it is enough to assume less: for \inp{short}, that some row has width $4$ and all rows of width $4$ are high in $i$; for \inp{full}, that all rows have width $5$; and for \inp{lead}, with the exception of seven tables, that there is a row $b$ of width $5$ that is high in $i$, and no row of width $4$ is joined to $b$ in colour $i$. A board as in \inp{wide} satisfies one of these three conditions, so it needs no computation of its own. In addition, tables that differ only in the colours of a few edges are combined. Such a \emph{form} is a table in which some edges between columns are left out, so that they are not used as conditions. After permuting the columns and, if necessary, exchanging $j$ and $k$, each of the $306$ tables agrees with one of $22$ forms on the other edges. So $22$ computations are enough for \inp{short} and \inp{full}. For \inp{lead} one of the forms has solutions. The seven tables belonging to it are the exception mentioned above, and they are treated separately. For them we assume all of alternative (2) of \inp{wide}, which also holds in \inp{lead}; so \inp{wide} needs no computation of its own here either. The additional conditions are used in the same way as for the exceptional tables.

\paragraph{Exceptional tables.} For the other $26$ tables the conditions above leave solutions. Here we also use the neighbourhoods in the colours $i$, $j$ and $k$ and, for \inp{short}, \inp{full} and \inp{lead}, the conditions of the statement on the other rows. If one of these colours is high at a row, the known part of the neighbourhood in this colour must embed in a table on $16$ vertices. If the row is solo in $c$, its neighbourhoods in the three colours carry tables on $14$ vertices. The statement allows a row to be solo in $c$ or to be high in certain colours. We call the row \emph{bad} if all of this is excluded in this way. A case of \inp{full} or \inp{lead} ends when there is a bad row, and a case of \inp{short} when there are two, since one is allowed. In \inp{full} we may take for the root a row that is high in $i$; if there is none, all rows are solo in $c$, which is contained in \inp{wide}. Unlike the conditions used for the ordinary tables, the statement \inp{lead} is not symmetric in $j$ and $k$; both orders of these colours are covered for each of the $26$ tables.

For \inp{wide} the search is different. It uses only that at most one row has width $4$ and at most seven rows are not solo in $c$. Among the rows of width $5$, let $x_0$ be the one whose word comes first in the list. Words are chosen for $x_0$ and for the five rows joined to it in one colour. The certificate contains the search for two colours, so that we can take one in which $x_0$ is not joined to the row of width $4$. For each of the ten other rows we consider the set of words that are compatible with these six. A case ends when one of these sets is empty, or after further case distinctions when eight rows have been found that are not solo in $c$, since only seven are allowed.

The reason why a set does not embed in a table is always a small pattern inside it: a three-colouring of four to six vertices that occurs in neither table on $16$ vertices, or one of six to nine vertices that occurs in none of the $651$ tables on $14$ vertices. In all there are $100$ patterns of the first kind and $1\,166$ of the second. That they do not occur is proved in the kernel by trying all positions.

\subsection{Two colours that are high everywhere (\inp{pair})}
Let $c$ and $i$ be high at every vertex. Since $59\cdot15$ is odd, some vertex $r$ has $d_i(r)=16$. We take these $16$ vertices as columns and $15$ vertices of $N_c(r)$ as rows. As before, $c$ is high at all rows and columns, and each row has four or five columns in colour $c$. Of the other colour it is enough to use that $i$ is high at one row, the root. In a table on $16$ vertices from which one vertex is deleted, ten vertices still have five neighbours of colour $i$; we take one of these rows as the root. The same method shows that there is no solution for any of the $2\cdot2$ pairs of a table on the columns and a table on the rows.

\section{What has been checked}\label{sec:check}
The proof consists of $15\,417$ Lean files and $1\,691$ files with packed certificates, together $11.0$~GB ($7.9$~GB compressed). It was checked with Lean~4.37.1. Besides Lean itself, no library is needed.
\begin{itemize}
\item \emph{Complete rebuild.} All files were compiled from the sources in an empty directory on a MacBook Pro (Apple M6, 12~cores, 32~GB of memory). This took $8.5$~hours, with at most nine files at a time; the running times of the single files add up to $76$~hours. The same was done on a second computer with another kind of processor and another operating system (Intel Core i9-10900, Linux). No file needed more than $9.3$~GB of memory.
\item \emph{Statements and axioms.} Lean confirmed that the final theorems have the statements written in a separate file, which uses only Lean's own library. For Theorem~\ref{thm:main} and for the theorems of Section~\ref{sec:cons}, Lean reports only the three axioms named in the introduction. The sources contain neither \texttt{sorry} (a gap in a proof) nor \texttt{native\_decide}, and no option that switches the kernel off.
\item \emph{A second checker.} The compiled files of the whole proof, and those of Lean's own library on which it depends, were also checked with con-leche~\cite{CL} ($17\,901$ files, about $76$~hours of processor time). This program is published by the developers of Lean (the Lean FRO) and is separate from the kernel of Lean, but it uses the same library for the arithmetic of large numbers. Under an assumption on set theory (an infinite sequence of universes) there is a proof in Lean that con-leche is consistent, that is, that it accepts no proof of \texttt{False}.
\item \emph{Further checks.} The program \texttt{leanchecker}, which comes with Lean and passes the contents of the compiled files to the kernel once more, accepted all $15\,417$ files. Another checker, nanoda, accepted the part of the proof that uses no certificates. It is written in Rust and does not use the GMP library.
\item \emph{Altered certificates.} Certificates altered in one place were rejected, except where the change gave another valid step or concerned an entry that the proof does not need. For example, of $24$ changes of a single digit in a list of steps, $19$ were rejected and five gave another valid step.
\end{itemize}
What has to be trusted is the kernel of Lean~4.37.1, including its arithmetic for large numbers, the three standard axioms, and the compiled files of Lean's own library, which we used as distributed. The search programs and the programs that wrote the certificates need not be trusted: in a build that starts from an empty directory, an error there can only lead to a file that Lean rejects.

\section{Consequences for more colours and Schur numbers}\label{sec:cons}
Let $M_k$ be the largest number of vertices of a good $k$-colouring. Then $M_k\le 1+kM_{k-1}$. If $k$ is even and $M_{k-1}\leq M$ with $M$ odd, equality $M_k=1+kM$ is impossible: every vertex would have degree $M$ in every colour, and a graph
with an odd number of vertices cannot be regular of odd degree.
\begin{proof}[Proof of Corollary~\ref{cor:schur}]
By Theorem~\ref{thm:main}, $M_4\le58$. Hence $M_5\le 1+5\cdot58=291$. By the parity remark, $M_6\le 6\cdot291=1\,746$, and $M_7\le1+7\cdot1\,746=12\,223$. The bounds for the Ramsey numbers are larger by one.
Given a partition of $\{1,\dots,N\}$ as in the definition of $S(7)$, colour the edge $xy$ of the complete graph on $\{0,\dots,N\}$ by the class of $|x-y|$. This is a good colouring, so $N+1\le12\,223$.
\end{proof}
\begin{sloppypar}
These bounds are also theorems of Lean without hypotheses. Their names are \texttt{Ramsey.ramsey5}, \texttt{Ramsey.ramsey6}, \texttt{Ramsey.ramsey7} and \texttt{Schur.schur7}.
\end{sloppypar}

\section*{Data and code}
The Lean proof with all certificates, the programs that produced the certificates, and instructions for checking the proof are archived at \url{https://doi.org/10.5281/zenodo.25917501}. Without the certificates, the same files are also available at \url{https://github.com/meeqinc/ramsey-3333-59}, together with records of the checks. The computations of version~1 remain available there and at \url{https://doi.org/10.5281/zenodo.25857729}.

\section*{Use of AI}
This work was carried out under the direction of the author, with AI systems doing most of the mathematical, programming and writing work. The systems used were Anthropic's Claude (mainly Opus 5.6 and Fable 5.2) and OpenAI Codex (GPT-6.3 Astra).

\end{document}